\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Sharp deterministic cubature rates for Sobolev spaces of small mixed smoothness},
  pdfauthor={Yiheng Fang}
}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Nzero}{\mathbb N_0}
\newcommand{\Wper}{W_{\mathrm{per}}}
\newcommand{\supp}{\operatorname{supp}}
\usepackage[noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\title{Sharp deterministic cubature rates for Sobolev spaces of small mixed smoothness}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
When the mixed smoothness of an integrand is only slightly above the threshold
for point evaluation, the logarithmic factors in a cubature error bound can
determine whether a rule achieves the best possible rate. For fixed dimension
$d\ge 2$, $2<p<\infty$, and $1/p<r\le 1/2$, we determine the optimal
deterministic worst-case integration error with at most $m$ evaluations on
Sobolev balls of dominating mixed smoothness, both for functions supported in
the unit cube and for periodic functions. Its order is
$m^{-r}(\log m)^{(d-1)(1-r)}$ below $r=1/2$ and
$m^{-1/2}(\log m)^{(d-1)/2}\sqrt{\log\log m}$ at $r=1/2$.
Known lattice rules attain these orders with nonnegative weights. Neither
moving the nodes nor allowing signed weights can improve the asymptotic order.
The lower bound uses a nonnegative smooth function vanishing at every given
node. The construction shares a region of admissible translates across
rectangles of different aspect ratios and uses a square-function estimate to
combine the contributions of multiple layers at the endpoint.
\end{abstract}

\vspace{4pt}
{\small
}

\section{Introduction}\label{sec:intro}
An error bound for a cubature rule gives a budget sufficient to achieve a
prescribed accuracy. A matching lower bound over all node sets determines
whether a different sampling geometry or a different weighting can reduce
that budget in order. For integrands with dominating mixed smoothness, each
coordinate contributes its own regularity scale, and there are many
rectangles of the same volume with different aspect ratios. The number of
such shapes influences the logarithmic factors in the integration error.
We obtain the sharp lower bound for arbitrary node sets throughout the
small-smoothness range $2<p<\infty$, $1/p<r\le 1/2$, in every fixed
dimension $d\ge 2$.

Write $\widehat f(\xi)=\int_{\R^d}e^{-ix\cdot\xi}f(x)\,dx$ and let $J^\sigma$
be the multiplier with symbol $\prod_{i=1}^d(1+\xi_i^2)^{\sigma/2}$.
On $\R^d$ we use the space $W=\{f:J^rf\in L^p\}$ of tempered distributions
with norm $\|f\|_W=\|J^rf\|_p$ and the supported subspace
\[
   W_0=\{f\in W:\supp f\subseteq[0,1]^d\}.
\]
On $\T^d=(\R/\Z)^d$ we use Haar probability measure and the modes
$e^{2\pi i k\cdot x}$, $k\in\Z^d$. The periodic space $\Wper$ consists of
distributions with norm $\|f\|_{\Wper}=\|\mathcal B_r f\|_p<\infty$, where
$\mathcal B_r$ has symbol $\prod_i b_r(k_i)$ and
\[
   b_r(0)=1,\qquad
   b_r(k)=|k|^r e^{i\pi r\,\operatorname{sgn}(k)/2}\quad(k\ne0).
\]
This is the periodic Sobolev norm defined by convolution with the
Bernoulli kernel of phase $r$. All point evaluations use the unique
continuous representatives established in \cref{sec:transfer}.

For $X=W_0$ or $X=\Wper$, let $P$ be a finite subset of the cube or the
torus, respectively. For weights $w\in\R^P$, set
\[
 e_X(P,w)=
 \sup_{\substack{f\ \mathrm{real}\\\|f\|_X\le1}}
 \left|\int f-\sum_{z\in P}w_z f(z)\right|.
\]
The integral is over the corresponding domain. Let $\kappa_m(X)$ be the
infimum of this error over $|P|\le m$ and real weights, and $\kappa_m^+(X)$
the infimum over the same node sets with nonnegative weights. For $m>e^e$
define
\begin{equation}\label{eq:rate}
 D(m)=
 \begin{cases}
  m^{-r}(\log m)^{(d-1)(1-r)}, & 1/p<r<1/2,\\
  m^{-1/2}(\log m)^{(d-1)/2}\sqrt{\log\log m}, & r=1/2 .
 \end{cases}
\end{equation}
Logs without a subscript are natural. We write $\lesssim$ for a bound up
to a constant and $\asymp$ when both bounds hold. These constants may depend
on $d,p,r$, and in lattice estimates on the fixed lattice and support box.

\begin{theorem}\label{thm:minimax}
Fix an integer $d\ge2$, $2<p<\infty$, and $1/p<r\le1/2$. There are
$c,C>0$ and an integer $m_0>e^e$, depending only on $d,p,r$, such that for
every integer $m\ge m_0$ and both $X=W_0$ and $X=\Wper$,
\[
       cD(m)\le\kappa_m(X)\le\kappa_m^+(X)\le CD(m).
\]
For each $P$ with $|P|\le m$, there is a nonnegative smooth $f$ with
$\|f\|_X=1$, $f|_P=0$, and $\int f\ge cD(m)$. When $X=W_0$, this
function has compact support in $(0,1)^d$.
\end{theorem}

High-dimensional numerical integration in spaces of dominating mixed smoothness
has been studied extensively through discrepancy bounds, quasi-Monte Carlo
constructions, and randomized cubature rules
\cite{Tem03,DKS13,HMOU16,KN17,MU17}. Ullrich and Ullrich
\cite[Corollary~5.3(ii)--(iii)]{UU16} obtained the upper rates in
\eqref{eq:rate} on the supported cube using Frolov cubature (see also
Bazarkhanov \cite{Baz21} for small-smoothness periodic upper bounds). The
periodic cutoff construction of Nguyen, Ullrich, and Ullrich
\cite[Theorem~1.4 and formula (1.7)]{NUU17} transfers these rates to the
torus. The general lower bound of \cite[Theorem~7.3(ii)]{UU16} (following
\cite{DU15}) has order $m^{-r}(\log m)^{(d-1)/2}$. The new lower bound gains a
factor $(\log m)^{(d-1)(1/2-r)}$ for $r<1/2$ and a factor $\sqrt{\log\log m}$
at $r=1/2$.

D\~ung, Temlyakov, and Ullrich \cite[Proposition~8.13]{DTU18} record
both small-smoothness rates for the bivariate Fibonacci rule. Their
Conjecture~8.30 asks for the corresponding periodic lower bound over all
rules in every fixed dimension. Theorem~\ref{thm:minimax} proves that
conjecture. For a different class of node sets, Gnewuch, Dick, Markhasin,
and Sickel \cite[Corollary~7(ii)]{GDMS26} give upper estimates for
equal-weight cubature on $(t,m,s)$-nets in mixed Bessel-potential spaces.
In the small-smoothness range, their logarithmic exponent can approach
$(d-1)(1-r)$ from above as the auxiliary integrability parameter
approaches $1/r$. The lower bound here identifies the sharp order when
the full choice of nodes and weights is available.

The proof constructs a nonnegative test from compactly supported
rectangular kernels. Within each group of shapes the kernels use the same
set of centers, from which translates meeting a node have been removed.
A dyadic square-function estimate charges the Sobolev norm once per
group. Below the endpoint one layer gives the desired bound. At the
endpoint each of order $\log\log m$ layers gives the same order of
integral and squared norm, so combining the layers yields the additional
square root. We establish the grouped norm estimate in
\cref{sec:group}, construct the test in \cref{sec:lower}, and assemble the
matching upper bounds in \cref{sec:upper}.

\section{A norm estimate for grouped rectangular kernels}\label{sec:group}
Choose an even nonnegative $\theta\in C_c^\infty(\R)$ supported in
$[-1,1]$ with integral one. Set $\theta_j(t)=2^j\theta(2^jt)$ and
$\Theta_s(x)=\prod_{i=1}^d\theta_{s_i}(x_i)$ for $s\in\Nzero^d$.
For a nonnegative multi-index $a$ write $|a|=\sum_i a_i$.

\begin{lemma}[Grouped convolution estimate]\label{lem:group}
Let $\mathcal G$ be a finite family of pairwise disjoint, nonempty finite
subsets of $\Nzero^d$. For each $G\in\mathcal G$ suppose $|s|=J_G$ for
all $s\in G$, and let $h_G\in L^p(\R^d)$. Then
\begin{equation}\label{eq:group}
  \left\|\sum_{G\in\mathcal G}\sum_{s\in G}\Theta_s*h_G\right\|_W^2
       \lesssim \sum_{G\in\mathcal G} 2^{2rJ_G}\|h_G\|_p^2 .
\end{equation}
The constant is uniform in the family, including the sizes of the groups.
\end{lemma}

\begin{proof}
Let $\varphi_0$ be an even, smooth cutoff, nonincreasing in $|t|$,
equal to one for $|t|\le1$ and zero for $|t|\ge3/2$. For $j\ge1$ put
$\varphi_j(t)=\varphi_0(2^{-j}t)-\varphi_0(2^{1-j}t)$. Let $\Delta_a$
have symbol $\prod_i\varphi_{a_i}(\xi_i)$. The mixed
Littlewood--Paley and lifting theorems
\cite[Definition~1.2(ii) and Theorems~1.9(ii), 1.15]{V06} give
\begin{equation}\label{eq:square}
    \|J^\sigma h\|_p\asymp
    \|(2^{\sigma|a|}\Delta_a h)_a\|_{L^p(\ell^2)}
    \qquad(\sigma=0,r).
\end{equation}
Here the square sum is taken pointwise before the $L^p$ norm. Write $M_i$
for the centered Hardy--Littlewood maximal operator in coordinate $i$,
and $M=M_d\circ\cdots\circ M_1$. The directional vector maximal
inequality \cite[Theorem~1.11]{V06}, iterated in the coordinates, gives
\begin{equation}\label{eq:maximal}
     \|(M g_b)_b\|_{L^p(\ell^2)}\lesssim
     \|(g_b)_b\|_{L^p(\ell^2)}.
\end{equation}
It applies to countable lists by monotone convergence.

We use the following elementary kernel estimate. If two fixed Schwartz
kernels are dilated at indices $u\le v$, the absolute value of their
convolution is bounded by a constant times
$D_u(x)=2^u(1+2^u|x|)^{-2}$. If $u<v$ and the finer kernel has
mean zero, the bound improves by $2^{u-v}$. In fact the coarse kernel
and its derivative are bounded by $CD_u$ and $C2^uD_u$. Under
translation by $y$, each bound costs at most $(1+2^u|y|)^2$.
Integrating this factor against the finer kernel uses a uniformly
bounded zeroth absolute moment. With mean zero, subtract the value of
the coarse kernel at $x$ and use the derivative bound and the weighted
first absolute moment, which is $O(2^{-v})$. Convolution with $D_u$ in
coordinate $i$ is bounded by a constant times $M_i$, by splitting the
integral into $|y|\le2^{-u}$ and annuli with radii $2^{\ell-u}$,
$\ell\ge1$. The annuli give a summable factor $2^{-\ell}$.

Use the companion symbols $\nu_0(t)=\varphi_0(t/2)$ and
$\nu_j(t)=\varphi_0(2^{-j}t/2)(1-\varphi_0(4\cdot2^{-j}t))$ for
$j\ge1$. Each is one on $\supp\varphi_j$, and the corresponding inverse
Fourier kernel has mean zero when $j\ge1$. Insert these symbols on
$\Delta_a h$. The coordinate estimate just proved gives
\begin{equation}\label{eq:block}
  |\Delta_a(\Theta_s*h)|
    \lesssim 2^{-\sum_i(a_i-s_i)_+} M(\Delta_a h),
       \qquad t_+=\max(t,0).
\end{equation}
The cancellation factor occurs in each coordinate where $a_i>s_i$.
The multiplier identity and the estimate hold on $L^p$ by convolution
with the integrable kernels.

Define the summable weight on $\Z^d$
\[
  \omega(v)=\prod_i 2^{-(1-r)(v_i)_+-r(-v_i)_+},
  \qquad B=\sum_{v\in\Z^d}\omega(v)<\infty .
\]
Write $F=\sum_G\sum_{s\in G}\Theta_s*h_G$ and
$\omega_G(a)=\sum_{s\in G}\omega(a-s)$. Multiplying \eqref{eq:block}
by $2^{r|a|}$ gives
$2^{r|a|}|\Delta_a F|\lesssim
\sum_G\omega_G(a)\,2^{rJ_G}M(\Delta_a h_G)$.
At each $a$, all offsets $a-s$ are distinct, so
$\sum_G\omega_G(a)\le B$. Weighted Cauchy--Schwarz and
$\omega_G(a)\le B$ give
\begin{equation}\label{eq:offsets}
  2^{2r|a|}|\Delta_a F|^2
  \lesssim B^2\sum_G 2^{2rJ_G}|M(\Delta_a h_G)|^2 .
\end{equation}
Sum over $a$ and apply \eqref{eq:square} and \eqref{eq:maximal}, with the
list in the latter indexed by $(a,G)$. Then the triangle inequality in
$L^{p/2}$ gives
\[
 \|F\|_W^2
 \lesssim \left\|\sum_G2^{2rJ_G}\sum_a|\Delta_a h_G|^2\right\|_{p/2}
 \le \sum_G2^{2rJ_G}\|(\Delta_a h_G)_a\|_{L^p(\ell^2)}^2 .
\]
Use \eqref{eq:square} at $\sigma=0$ to conclude.
\end{proof}

\section{The lower bound for arbitrary nodes}\label{sec:lower}
Represent the nodes by $P\subset[0,1]^d$ on the cube or
$P\subset[0,1)^d$ on the torus. Set
\[
 L=\lceil\log_2 m\rceil,\quad K=L^{d-1},\quad
 H=\lfloor\log_2 K\rfloor,\quad J_v=L+v+2d+1\quad(0\le v\le H).
\]
At layer $v$ take every $s$ with $s_i\ge3$ and $|s|=J_v$.
There are $T_v=\binom{J_v-3d+d-1}{d-1}$ such shapes, by subtracting
three from each coordinate. Since $H=O_d(\log L)$, the $d-1$ numerator
factors in the binomial coefficient are comparable to $L$, uniformly in
$v$, for sufficiently large $L$. Thus $T_v\asymp K$. Partition the
layer into groups of size $2^v$ and at most one smaller nonempty group.
The number of groups is at most $1+T_v/2^v\lesssim K2^{-v}$, using
$2^v\le K$.

For each group $G$ in layer $v$, use the common set of centers
\[
 E_G=[1/4,3/4]^d\setminus
  \bigcup_{\substack{z\in P\\s\in G}}
  \left(z+\prod_{i=1}^d[-2^{-s_i},2^{-s_i}]\right).
\]
The volume of the union is at most
\begin{equation}\label{eq:volume}
     m\,2^v\,2^{d-J_v}\le 2^{-d-1}.
\end{equation}
Consequently $|E_G|\ge2^{-d-1}$. For each $s\in G$, the convolution
$\Theta_s*\mathbf 1_{E_G}$ is smooth and nonnegative. It is supported
in $[1/8,7/8]^d$ because $s_i\ge 3$, it vanishes on $P$ by the
definition of $E_G$, and its integral is $|E_G|$ since $\Theta_s$ has
unit mass.

Let $V$ be a nonempty set of layers and take $F$ to be the sum of all
these convolutions on the layers in $V$. Each layer has $\asymp K$
summands, and $\|\mathbf 1_{E_G}\|_p\le1$. By \cref{lem:group},
\begin{equation}\label{eq:lower-layers}
   \int F\gtrsim K|V|,\qquad
   \|F\|_W^2\lesssim K\,2^{2rL}\sum_{v\in V}2^{(2r-1)v}.
\end{equation}
If $r<1/2$, choose $V=\{H\}$. Since $2^H\asymp K$, the squared
norm is at most a constant times $2^{2rL}K^{2r}$. Dividing by the
norm gives a lower bound of order $2^{-rL}K^{1-r}$. If $r=1/2$,
choose every layer. The integral is at least a constant times
$K(H+1)$ and the squared norm is at most a constant times
$2^LK(H+1)$. Their quotient after taking the square root in the
denominator has order at least $2^{-L/2}\sqrt{K(H+1)}$.
Since $2^L\asymp m$, $K\asymp(\log m)^{d-1}$, and
$H+1\asymp\log\log m$, these are the bounds in \eqref{eq:rate}.

On the cube use $F/\|F\|_W$. On the torus periodize $F$ and normalize
in $\Wper$. The periodization preserves its integral and node values
and has norm at most a constant times $\|F\|_W$ by
\cref{lem:transfers}. In either case the integral of the normalized
test is a lower bound for the error for every choice of weights on $P$.
This proves the lower bound of \cref{thm:minimax}.

\section{Periodization and cutoff}\label{sec:transfer}
Let $J_{\T}^r$ have symbol $\prod_i(1+4\pi^2 k_i^2)^{r/2}$.
The ratio of its one-dimensional symbol to $b_r(k)$ is one at zero.
For $k\ne0$ the ratio is
\[
   (4\pi^2+k^{-2})^{r/2}e^{-i\pi r\,\operatorname{sgn}(k)/2}.
\]
Both the ratio and its reciprocal are bounded and have
uniformly bounded variation on positive and negative dyadic integer
intervals, by monotonicity of their moduli and constant phase on
each half-line. The periodic Marcinkiewicz multiplier theorem
\cite[Theorem~11.10]{DTU18}, applied in each coordinate by Fubini,
gives $\|J_{\T}^rf\|_p\asymp\|f\|_{\Wper}$. The Fourier coefficients
of the Bernoulli kernel at phase $r$ in
\cite[Definition~3.1]{DTU18} are $\prod_i b_r(k_i)^{-1}$ after changing
the period from $2\pi$ to one. This identifies the norm used in
Conjecture~8.30 of that reference.

In one dimension the inverse Bessel multiplier has kernel
\[
 G_r(x)=\frac1{\Gamma(r/2)}
 \int_0^\infty e^{-t}t^{r/2-1}(4\pi t)^{-1/2}e^{-x^2/(4t)}\,dt .
\]
This follows from the Fourier transform of the Gaussian and the gamma
integral. The kernel is nonnegative with mass one, and its integer
periodization is the corresponding inverse kernel on $\T$.
For $0<|x|\le1$, dropping $e^{-t}$ and substituting $u=x^2/(4t)$
gives $G_r(x)\lesssim |x|^{r-1}$. For $|x|\ge1$, using
$e^{-x^2/(4t)}\lesssim t^{3/2}|x|^{-3}$ gives a bound by
$C_r|x|^{-3}$. Thus both kernels belong to $L^q$ for $q=p/(p-1)$
because $q(r-1)>-1$. Their tensor products give continuous
representatives via H\"older's inequality and continuity of
translations in $L^q$. The representatives are unique by equality
almost everywhere, and these estimates bound their supremum norms.
In particular, smooth periodic approximations obtained by smoothing
$J_{\T}^rf$ converge both in $\Wper$ and uniformly.

\begin{lemma}[Transfers between the line and the torus]\label{lem:transfers}
For a fixed box $\Omega$, the periodization of any smooth $h$ supported
in $\Omega$ has $\Wper$ norm at most $C_\Omega\|h\|_W$. If
$\Omega\subset(0,1)^d$, periodization preserves the integral and all
values on $[0,1)^d$. Conversely, for any fixed
$\chi\in C_c^\infty(\R)$ the lift
$x\mapsto f(x\bmod 1)\prod_i\chi(x_i)$ has $W$ norm at most
$C_\chi\|f\|_{\Wper}$.
\end{lemma}

\begin{proof}
Write $J_1^r$ and $J_{\T,1}^r$ for the one-dimensional factors,
$H_t$ for convolution with the Gaussian of variance $2t$ on the
line or its periodization, and $\alpha=r/2$.
On smooth inputs the one-dimensional formula is
\begin{equation}\label{eq:heat}
   J_1^rh=h+\frac{\alpha}{\Gamma(1-\alpha)}
         \int_0^\infty e^{-t}t^{-1-\alpha}(h-H_t h)\,dt ,
\end{equation}
with $J_{\T,1}^r$ in the periodic case. Indeed the corresponding
scalar multiplier is $(1+z)^\alpha$: differentiating the scalar
integral in $z$ gives $\alpha(1+z)^{\alpha-1}$, and the multiplier
equals one at $z=0$.

Suppose $h$ is supported in a fixed interval $I$. At distance at least
one from $I$, the same Gaussian bound used for $G_r$ gives from
\eqref{eq:heat}
\[
   |J_1^rh(x)|\lesssim \int_I |x-y|^{-3}|h(y)|\,dy.
\]
It follows that the sum of integer translates of $J_1^rh$ on $[0,1)$
converges in $L^p$ with norm bounded by
$C_I(\|J_1^rh\|_p+\|h\|_p)$. Finitely many near translates are
bounded by $\|J_1^rh\|_p$, and the far translates are bounded by the
summable tails and H\"older's inequality on $I$. The Fourier
coefficients of the sum are $(1+4\pi^2 k^2)^{r/2}\widehat h(2\pi k)$,
by unfolding the integral. Thus the sum is $J_{\T,1}^r$ applied to
the periodization of $h$. The mass-one inverse kernel gives
$\|h\|_p\le\|J_1^rh\|_p$. The same bounds hold in joint $L^p$ by
Fubini and apply successively to each coordinate, since operations
in other coordinates preserve support in the current coordinate.
This yields the first norm bound. For interior support only the
original translate contributes on $[0,1)^d$, and unfolding always
preserves the integral.

For the cutoff estimate, let $h$ be smooth and periodic on $\T$.
By \eqref{eq:heat}, the difference $J_1^r(\chi h)-\chi J_{\T,1}^rh$
is the integral of $\chi H_t h-H_t(\chi h)$ against the weight in
\eqref{eq:heat}. For a translation by $y$, the difference
$\chi(x)-\chi(x-y)$ is supported in two intervals of fixed length
and has supremum at most $C_\chi\min(|y|,1)$. Therefore
\[
 \|(\chi(\cdot)-\chi(\cdot-y))h(\cdot-y)\|_{L^p(\R)}
\le C_\chi\min(|y|,1)\|h\|_{L^p(\T)} .
\]
Integrating against the Gaussian gives a bound by
$C_\chi\min(\sqrt t,1)\|h\|_{L^p(\T)}$, integrable against
$e^{-t}t^{-1-\alpha}$ since $r<1$. The term
$\chi J_{\T,1}^rh$ is bounded by $C_\chi\|J_{\T,1}^rh\|_p$, and
$\|h\|_p\le\|J_{\T,1}^rh\|_p$ follows from the mass-one inverse.
Iterate in the coordinates by Fubini. Periodic smooth approximation
gives the asserted bound for all $f\in\Wper$, with uniform convergence
identifying the limit with the stated lift.
\end{proof}

\section{Matching positive-weight rules}\label{sec:upper}
Choose a real matrix $A$ with $|\det A|=1$ and
\begin{equation}\label{eq:admissible}
  \inf_{u\in A^{-\mathsf T}\Z^d\setminus\{0\}}
        \prod_{i=1}^d |u_i|>0 .
\end{equation}
A matrix with this property exists in every $d\ge2$, as shown in
\cref{sec:lattice}. Given a fixed axis-parallel box $\Omega$ and
a shift $\tau\in\R^d$, define
\[
  Q_{n,\tau}^{\Omega}(f)=
   \frac1n\!\!\sum_{z\in(\tau+n^{-1/d}A\Z^d)\cap\Omega}\!\! f(z).
\]
The matching supported-cube rates are those of
\cite[Corollary~5.3(ii)--(iii)]{UU16}. For the rule above,
\cref{sec:shift} gives the corresponding estimate for any fixed support
box, with the constant uniform over all translations. In particular,
for $\Omega=[0,1]^d$, the number of nodes is $\asymp n$ and the error
on $W_0$ is $\lesssim D(n)$. Applying the lower bound with budget
$\lceil C_A n\rceil$ bounds the worst-case error below by a constant
times $D(n)$ as well. We obtain the following consequence.

\begin{corollary}\label{cor:shift}
Under the hypotheses of \cref{thm:minimax}, if $|\det A|=1$ and
\eqref{eq:admissible} holds, the rule $Q_{n,\tau}^{[0,1]^d}$ uses
$\asymp n$ nodes and has worst-case error $\asymp D(n)$ on $W_0$
for all sufficiently large $n$, uniformly in $\tau\in\R^d$.
\end{corollary}

For the torus use the periodic cutoff rule of Nguyen, Ullrich, and
Ullrich \cite[Theorem~1.4 and formula (1.7)]{NUU17}
(formula (1.11) in the preprint). Choose a nonnegative smooth bump
$\rho$ supported in $[-1,1]$ and positive on $(-1,1)$. Then
\[
 \chi(t)=\frac{\rho(t)}{\sum_{j\in\Z}\rho(t+j)},\qquad
 \psi(x)=\prod_i\chi(x_i)
\]
are smooth and nonnegative, and $\sum_{k\in\Z^d}\psi(x+k)=1$.
For $F(x)=\psi(x)f(x\bmod1)$, splitting $\R^d$ into unit cubes gives
$\int_{\R^d}F=\int_{\T^d}f$, and \cref{lem:transfers} gives
$\|F\|_W\lesssim\|f\|_{\Wper}$. Apply $Q_{n,0}^{[-1,1]^d}$ to $F$.
The resulting torus nodes are $z\bmod1$, with weights $\psi(z)/n$.
Adding the weights of coincident nodes preserves nonnegativity and
leaves at most $C_A n$ nodes. The rule has error at most a constant
times $D(n)$ by the supported-box estimate.

Choose $n=\lfloor m/C_A\rfloor$ with $C_A\ge1$ fixed and large enough
for the node counts on both support boxes. The fixed proportional
rescaling gives $D(n)\asymp D(m)$ for large $m$. Thus each rule meets
the evaluation budget and proves the upper bound in
\cref{thm:minimax}.

\appendix
\section{The Frolov estimate uniform in translation}\label{sec:shift}
We give details of the shifted estimate using the Fourier argument of
Ullrich and Ullrich \cite[Section~5.1]{UU16}. Under \eqref{eq:admissible},
for any fixed bounded axis-parallel box $\Omega$ we prove
\begin{equation}\label{eq:shift}
   \left|\int_{\R^d}f-Q_{n,\tau}^{\Omega}(f)\right|
   \lesssim D(n)\|f\|_W
   \qquad(\supp f\subseteq\Omega),
\end{equation}
uniformly in $\tau$ for sufficiently large $n$.

\subsection{Lattice counts}
Let $T=n^{-1/d}A$ and $B_n=2\pi T^{-\mathsf T}$. By
\eqref{eq:admissible}, for distinct points of $B_n\Z^d$ the product of
their absolute coordinate differences is at least $\gamma n$ for a
fixed $\gamma>0$. An axis-parallel box of volume $U>0$ therefore
contains at most $\lfloor U/(\gamma n)\rfloor+1$ dual points. To see
this, divide its first side into that many strips of equal width, and
assign boundary points to only one strip. Two points assigned to the
same strip have product of coordinate differences at most its volume,
which is strictly less than $\gamma n$.

Cells $z+T[-1/2,1/2)^d$ centered at $z\in\tau+T\Z^d$ tile space.
They have volume $1/n$ and lie within sup-norm distance
$\delta_n=n^{-1/d}\max_{u\in[-1/2,1/2]^d}\|Au\|_\infty$ of their
centers. Cells with centers in $\Omega$ lie in its
$\delta_n$-enlargement, yielding $O_{A,\Omega}(n)$ nodes uniformly in
$\tau$. For the unit cube, those cells cover its $\delta_n$-erosion,
so the node count is at least $n(1-2\delta_n)^d$ for large $n$.

\subsection{Local kernels and lattice periodization}
Use the dyadic partition of \cref{sec:group}. Put $\eta=\theta_2$,
$\Psi_0=\eta$, and $\Psi_j(t)=2^j(-\eta'')(2^jt)$ for $j\ge1$.
Then $\widehat\eta(t)\ge\cos(1/2)>0$ for $|t|\le2$ by evenness,
unit mass, and support in $[-1/4,1/4]$. For $j\ge1$,
$\widehat\Psi_j(t)=(2^{-j}t)^2\widehat\eta(2^{-j}t)$. Thus
$\lambda_j=\varphi_j/\widehat\Psi_j$ on a neighborhood of
$\supp\varphi_j$, extended by zero outside the support, is a smooth
symbol, and the high-index symbols are rescalings of one fixed symbol.
Write $\Psi_a=\bigotimes_i\Psi_{a_i}$, $\lambda_a(\xi)=\prod_i
\lambda_{a_i}(\xi_i)$, and $K_a=\mathcal F^{-1}\lambda_a$.
Then
\begin{equation}\label{eq:local-symbol}
  \lambda_a\widehat\Psi_a=\prod_i\varphi_{a_i},
  \qquad \sup_a(\|\lambda_a\|_\infty+\|K_a\|_1)<\infty .
\end{equation}
Moreover,
\begin{equation}\label{eq:local-norm}
   \|(2^{r|a|}\Psi_a*f)_a\|_{L^p(\ell^2)}\lesssim \|f\|_W .
\end{equation}
For this estimate insert $\sum_b\Delta_b f=f$ and the companion
symbols $\nu_{b_i}$ on each block. When $a_i\ne b_i$, the finer kernel
has mean zero, since its index is positive. The kernel estimate
from \cref{sec:group} gives
\[
  2^{r|a|}|\Psi_a*\Delta_b f|
     \lesssim
     \prod_i2^{-|a_i-b_i|+r(a_i-b_i)}
     \, M(2^{r|b|}\Delta_b f).
\]
The offset sequence on the right is summable since $0<r<1$.
Extend the block list by zero to $\Z^d$. Apply the triangle inequality
to translates of this list in $\ell^2$, followed by \eqref{eq:maximal}
and \eqref{eq:square}. This gives \eqref{eq:local-norm} first for
finite block sums. The rectangular partial sums of the partition
converge in distributions, and the same estimate on weighted input
tails gives convergence in $L^p(\ell^2)$ of the outputs.

For smooth compactly supported $h$ define the function on $\T^d$
\[
     \mathcal P_\tau h(y)=\frac1n\sum_{k\in\Z^d} h(T(y+k)+\tau).
\]
Its Fourier coefficient at $\ell$ is
$e^{i B_n\ell\cdot\tau}\widehat h(B_n\ell)$: unfold $y+k$ and use
$x=T(y+k)+\tau$ with $|\det T|=1/n$. The same identity holds for
Schwartz $h$ by absolute convergence. For a list $(h_a)_a$ supported
in a common fixed box there are at most $Cn$ active summands for
every $y$, by the cell count. The triangle inequality in $\ell^2$
and H\"older's inequality over those summands yield
\[
   \|(\mathcal P_\tau h_a)_a\|_{L^p(\ell^2)}^p
      \le (Cn)^{p-1}n^{-p}
        \int_{[0,1]^d}\sum_k \|(h_a(T(y+k)+\tau))_a\|_{\ell^2}^p\,dy .
\]
Unfolding changes the integral on the right to $n$ times the
$p$th power of the line-space list norm. Thus
\begin{equation}\label{eq:lattice-list}
   \|(\mathcal P_\tau h_a)_a\|_{L^p(\ell^2)}
          \lesssim \|(h_a)_a\|_{L^p(\ell^2)} .
\end{equation}

\subsection{The error and the logarithmic factors}\label{sec:shift-rates}
For smooth $f$ supported in $\Omega$, $Q_{n,\tau}^\Omega(f)=
\mathcal P_\tau f(0)$, and the constant Fourier coefficient is $\int f$.
Let $Z_a(y)=\sum_{\ell\ne0}\lambda_a(B_n\ell)e^{2\pi i\ell\cdot y}$.
Then, using \eqref{eq:local-symbol},
\[
 Q_{n,\tau}^\Omega(f)-\int f
   =\sum_a\int_{\T^d}\mathcal P_\tau(\Psi_a*f)(y)
                              \overline{Z_a(y)}\,dy .
\]
The symbols $\lambda_a$ are real, and the rearrangement is absolutely
convergent because $\sum_\ell|\widehat f(B_n\ell)|<\infty$ and the
nonnegative dyadic partition sums to one. The supports of $\Psi_a*f$
lie in one fixed enlarged box. Cauchy--Schwarz in $a$, H\"older in
$y$, and \eqref{eq:local-norm}--\eqref{eq:lattice-list} bound the
absolute error by
\begin{equation}\label{eq:dual-norm}
 C\|f\|_W\,\|(2^{-r|a|}Z_a)_a\|_{L^q(\ell^2)},
       \qquad q=p/(p-1)<2 .
\end{equation}
We estimate this list norm by first restricting to finite lists and
then using monotone convergence.

On $\supp\lambda_a$ one has $|\xi_i|\le(3/2)2^{a_i}$. Let
$L=\lfloor\log_2 n\rfloor$ and $j_0=L-C_0$, with the fixed integer
$C_0\ge0$ chosen so that $(3/2)^d2^{-C_0}<\gamma$. If $|a|<j_0$,
the support contains no nonzero dual point, by the product bound.
For $|a|\ge j_0$, the enclosing box has volume $O(2^{|a|})$, and
$2^{|a|}/n\ge 2^{-C_0-1}$, so the strip count is $O(2^{|a|}/n)$.
By Parseval and the triangle inequality, respectively,
\[
   \|Z_a\|_2^2\lesssim 2^{|a|}/n,\qquad
   \|Z_a\|_\infty\lesssim 2^{|a|}/n .
\]
Also $Z_a=\mathcal P_0K_a-\lambda_a(0)$ by the Fourier coefficient
formula, and hence $\|Z_a\|_1\le 2\|K_a\|_1\lesssim1$ by unfolding.
Using $q-1=q/p$ gives
$\|Z_a\|_q^q\le \|Z_a\|_\infty^{q-1}\|Z_a\|_1
\lesssim (2^{|a|}/n)^{q/p}$.

Set $K=L^{d-1}$ and $H=\lfloor\log_2 K\rfloor$. At level $j$ there
are $\binom{j+d-1}{d-1}$ multi-indices $a$ with $|a|=j$.
There are $O(K)$ such indices per level on $j_0,\dots,j_0+H$.
On the probability torus, $L^2$ dominates $L^q$, so the square of
the contribution from these levels is at most
\begin{equation}\label{eq:upper-low}
   C n^{-2r}K\sum_{v=0}^H 2^{(1-2r)v}.
\end{equation}
The geometric sum bounds this by $Cn^{-2r}K^{2-2r}$ for $r<1/2$,
and at the endpoint it is $Cn^{-1}K(H+1)$.

On levels $j=j_0+H+t$, $t\ge1$, the binomial count is
$O(K(1+t)^{d-1})$. Since $q/2<1$, the $q$th power of the tail norm
in \eqref{eq:dual-norm} is bounded by summing the $q$th powers
of the individual terms. The bound just obtained for $\|Z_a\|_q$
then gives
\begin{equation}\label{eq:upper-tail}
  C n^{-rq}K\,2^{-q(r-1/p)H}
       \sum_{t\ge1} (1+t)^{d-1}2^{-q(r-1/p)t}.
\end{equation}
The series converges as $r>1/p$. Taking the $q$th root and using
$2^H\asymp K$ gives $O(n^{-r}K^{1-r})$. Together
\eqref{eq:upper-low} and \eqref{eq:upper-tail} bound
\eqref{eq:dual-norm} by $CD(n)\|f\|_W$.

For general $f\in W$ supported in $\Omega$, mollify with compactly
supported smooth approximate identities. They commute with $J^r$,
give convergence in $W$ and hence uniformly by \cref{sec:transfer},
and keep all supports in a single enlarged box. For fixed $n,\tau$
the lattice sum over that box is finite and converges to the original
sum, while the integrals converge by uniform convergence on the box.
The bound for the enlarged box therefore proves \eqref{eq:shift}.

\section{A lattice in every dimension}\label{sec:lattice}
Let $P_d(t)=\prod_{j=1}^d(t-4j)+2$. The product changes sign
between $4j-1$ and $4j+1$ and its magnitude at both endpoints is
at least $3^{d-1}>2$. The $d$ disjoint intervals thus contain $d$
distinct real roots $\xi_j$. The polynomial reduces to $t^d$ modulo
two, and its constant term is two modulo four, so it is irreducible
by Eisenstein's criterion.

Let $V_{ij}=\xi_i^{j-1}$ and $A=|\det V|^{-1/d}V$. If $g$ is a
nonzero integer polynomial of degree less than $d$, multiplication by
$g$ modulo $P_d$ has an integral matrix on the monomial basis.
Evaluation at the roots diagonalizes the matrix, so its determinant
$\prod_i g(\xi_i)$ is an integer. The determinant is nonzero by
irreducibility. In particular $\prod_i|(Vz)_i|\ge1$ for
$z\in\Z^d\setminus\{0\}$.

Let $D_0=\operatorname{diag}(1/P_d'(\xi_i))$ and
$M_0=V^{\mathsf T}D_0V$. For $k\ge0$ the sum
$\sum_i \xi_i^k/P_d'(\xi_i)$ is the coefficient of $t^{d-1}$ in the
remainder of $t^k$ modulo $P_d$, by taking leading coefficients in its
Lagrange interpolation formula. These sums are integers and are zero
for $k<d-1$ and one for $k=d-1$. Reversing the columns of $M_0$
therefore gives a lower unit triangular integer matrix, so
$M_0^{-1}\Z^d=\Z^d$. Now $V^{-\mathsf T}=D_0VM_0^{-1}$, and for
$z\in\Z^d\setminus\{0\}$ the preceding product bound gives
\begin{equation}\label{eq:dual-product}
   \prod_i |(A^{-\mathsf T}z)_i|
       \ge \frac{|\det V|}{\prod_i|P_d'(\xi_i)|}>0 .
\end{equation}
This gives \eqref{eq:admissible} and completes the construction.

\section*{Data and code availability}
This paper is a theoretical mathematical proof; no empirical datasets were generated or analyzed.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}